\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,graphicx,xcolor,booktabs}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Forcing automorphy by congruences between endoscopic groups},
 pdfsubject={A multiplicity comparison in E8 and finite-image reciprocity for split E6 over the rationals}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\R}{\mathbb R}
\newcommand{\GQ}{\operatorname{Gal}(\overline{\Q}/\Q)}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\scsix}{E_{6,\mathrm{sc}}}
\newcommand{\adsix}{E_{6,\mathrm{ad}}}
\newcommand{\Frob}{\operatorname{Frob}}

\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\oc}{\mathcal O}
\newcommand{\wh}{\widehat}
\newcommand{\sect}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\prf}[1]{\hyperref[#1]{Proposition~\ref*{#1}}}
\newcommand{\lrf}[1]{\hyperref[#1]{Lemma~\ref*{#1}}}
\newcommand{\thf}[1]{\hyperref[#1]{Theorem~\ref*{#1}}}
\begin{document}
\begin{center}
{\fontsize{15.7}{19}\selectfont\bfseries Forcing automorphy by congruences between endoscopic groups\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
Can counting cusp forms on one group force the existence of a cusp form
on another? We prove that this happens for two distinct endoscopic groups
of split \(E_8\) over \(\Q\). For a family of prescribed \(E_8\) Hecke
eigenvalues, a multiplicity calculation on the group of type \(A_8\)
forces a cusp form on the group of type \(E_6+A_2\) with the same
\(E_8\) eigenvalues. The congruence relates sums of automorphic
multiplicities. The eigenvalues agree exactly in characteristic zero.

We apply this result to Langlands reciprocity for split simply
connected \(E_6\) over \(\Q\). We construct an infinite family of
Galois representations with elliptic image \(C_{19}\rtimes C_9\)
in complex adjoint \(E_6\), each ramified at just two primes.
For each member of the family we prove that its Frobenius classes
at all unramified primes are the Satake classes of a single
cuspidal automorphic representation.
\end{abstract}

\section{Counting by rows and by columns}\label{opening}

Arrange nine integers in a square. Suppose two row totals are equal
and the third differs from them by one. Can all three column totals
be equal? They cannot. Adding by rows gives a total of the form
\(3n\pm1\), whereas three equal column totals would give a multiple of three.

We will use this observation to find cusp forms on an exceptional
group. The two groups we wish to compare have types \(A_8\) and
\(E_6+A_2\). Their complex dual groups both embed in \(E_8\), so
we can compare their Hecke eigenvalues as conjugacy classes in
\(E_8\). On the \(A_8\) side we can produce a list of such classes
using automorphic induction on \(\GL_9\). Why should the same list
occur on the other group?

We do the counting on split \(E_8\). Fix the local representation
at every place except one prime \(q\). There we test for nine
representations of compact subgroups, called types. Each entry
\(m_{ij}\) counts occurrences of one type in the cuspidal spectrum,
with multiplicity. We group the types into rows and columns as
shown, with totals \(R_i\) and \(C_j\).

\begin{center}
\includegraphics[width=.95\linewidth]{diagram.pdf}
\end{center}

The stabilized trace formula relates a weighted sum of the row
totals to a trace on the group of type \(A_8\). Computing this
trace gives the difference of one. The formula relates a weighted
sum of the column totals to a trace on the group of type
\(E_6+A_2\). If that group supplied no cusp form with the
prescribed eigenvalues, its trace would vanish and the column
totals would all agree. The row count rules this out.

\subsection{Where the congruence enters}\label{square}

Let \(\zeta=\exp(2\pi i/3)\). Weighting first by rows and then by columns gives
\[
   S_a=R_0+\zeta R_1+\zeta^2R_2,\qquad
   S_b=C_0+\zeta C_1+\zeta^2C_2 .
\]
The subscripts \(a,b\) will denote the two elements of the dual group
of \(E_8\) that give these weights. All rational relations among
\(1,\zeta,\zeta^2\) are multiples of
\(1+\zeta+\zeta^2=0\), so \(S_b=0\)
precisely when the column totals agree. On the other hand,
\[
  2|S_a|^2=(R_0-R_1)^2+(R_1-R_2)^2+(R_2-R_0)^2 .
\]
We will compute \(|S_a|=1\). The three squares must then be
\(0,1,1\) in some order. This is precisely the row condition.

Equivalently, because all three weights reduce to one,
\begin{equation}\label{congruence}
 S_a\equiv \sum_{i,j}m_{ij}\equiv S_b\pmod{1-\zeta}
                     \quad\text{in }\Z[\zeta].
\end{equation}
Since \(|S_a|=1\), its inverse is its complex conjugate, also in
\(\Z[\zeta]\). Thus \(S_a\) is a unit and \(S_b\) cannot vanish.
Knowing only that \(S_a\ne0\) would still allow \(S_a\) to be
divisible by three. This is why we need an absolute count.

The Hecke eigenvalues have already been fixed over \(\C\) when we
apply \eqref{congruence}. Every entry of the square refers to those
same eigenvalues. This is why the conclusion gives exact agreement
even though the argument uses reduction modulo a prime above three.

\subsection{The endoscopic nonvanishing theorem}\label{twogroups}

Write \(\scsix,\adsix\) for the simply connected and adjoint forms
of \(E_6\). We work with the split groups
\[
   G=E_8,\qquad H=\SL_9/\mu_3,\qquad
   J=(\scsix\times\SL_3)/\mu_3 ,
\]
where the last quotient is by a diagonal central subgroup. Write
\(\wh X\) for the complex dual of a group \(X\). The endoscopic
inclusions \(\iota_H:\wh H\hookrightarrow\wh G\) and
\(\iota_J:\wh J\hookrightarrow\wh G\) are specified in \sect{dual}.
At an unramified prime the Hecke eigenvalues of a representation
of \(X\) specify a semisimple conjugacy class in \(\wh X\), its
Satake class. We compare such classes by taking their images in
\(\wh G\), always up to conjugacy there.

Here are the systems to which our result applies. Let \(K\) be the
degree-nine subfield of \(\Q(\zeta_{37})\), where \(\zeta_d\) denotes a
primitive \(d\)-th root of unity. This subfield exists and is
unique since the cyclotomic group is cyclic of order \(36=4\cdot9\). In \sect{vary} we construct
determinant-one representations \(R_9\) of \(\GQ\) by inducing
finite-order characters of \(K\). Their ramified primes are
\(37,q,s\). The prime \(q\) supplies our nine types. We will vary the
auxiliary prime \(s\). For \(p\notin\{37,q,s\}\) put
\[
           c_p=[\iota_H(\overline{R_9(\Frob_p)})] ,
\]
where the bar denotes passage from \(\SL_9(\C)\) to \(\wh H\).
We use normalized Satake classes. Parameter zero at infinity
refers to the spherical parameter of normalized induction from
the trivial torus character.

\begin{theorem}[Endoscopic nonvanishing]\label{forced}
For each \(R_9\) of \sect{mono}, the nine multiplicities on \(G\)
defined in \sect{mark} and \sect{extract} have row totals
\(n,n,n\pm1\) in some order. There exist cuspidal automorphic
representations \(\pi_H,\pi_J\) on \(H,J\), respectively, spherical
at infinity with parameter zero and unramified outside \(37,q,s\),
such that for every \(p\notin\{37,q,s\}\)
\[
    \iota_H\bigl(\Sat(\pi_{H,p})\bigr)
        = c_p =
    \iota_J\bigl(\Sat(\pi_{J,p})\bigr).
\]
\end{theorem}

We prove this in \sect{forceproof}, with additional conditions at the
three ramified primes. Each class \(c_p\) meets both dual subgroups by construction.
The global assertion is that on each group a single cuspidal
representation realizes the entire list.

\subsection{The application to reciprocity}\label{statement}

How do we extract a result on \(E_6\) alone? We design the inducing
character so that one part determines the \(E_6\) parameter and
another lets us recognize it inside \(E_8\). The auxiliary prime
\(s\) will affect only the second part.

The fixed field \(K\) ramifies only at \(37\). Take a cyclic extension
of \(K\) of degree nineteen, ramified only at the prime above \(q\).
The choice of degrees comes from \(4\) having order nine modulo
nineteen. It gives an orbit of nine distinct characters of a
cyclic group of order nineteen, which we can put on the nine
coordinate lines of \(\SL_9\).

For a first example take \(q=647429\), which allows the simpler of
our two constructions. This prime is inert in \(K\) and
\(q\equiv4\pmod{19}\). Choose a surjection from the ray class group
of \(K\) of modulus \(q\oc_K\) onto \(\Z/19\). We verify its existence
in \sect{field} and Appendix~\ref{certs}. The corresponding field
\(M_{19}\) is Galois over \(\Q\), with group
\[
 \Gamma_{19}=\langle u,w\mid u^{19}=w^9=1,\quad wuw^{-1}=u^4\rangle .
\]
Here \(u\) generates \(\Gal(M_{19}/K)\) and corresponds to
\(1\in\Z/19\) under the chosen surjection. The element \(w\)
lifts arithmetic Frobenius at \(q\) in \(K/\Q\). In \(\SL_9(\C)\) put
\begin{equation}\label{target}
  u=\operatorname{diag}(\zeta_{19}^{\,4^j})_{j=0}^8,\qquad
  we_j=e_{j-1}\quad(j\bmod 9).
\end{equation}
In \(\SL_9/\mu_3\subset E_8\) both elements commute with the image of
\(\operatorname{diag}(\zeta^j)_{j=0}^8\). Its centralizer in \(E_8\) has
type \(E_6+A_2\). Project to its adjoint \(E_6\) factor. Denote the
resulting homomorphism of \(\GQ\) by \(r_6\). We fix this identification
of the factor throughout. Section~\ref{dual} verifies the description.

\begin{theorem}\label{main}
For \(q=647429\) and the choices above, \(r_6\) has image of order \(171\)
and finite centralizer in \(\adsix(\C)\). There is a cuspidal automorphic
representation \(\pi\) of the split group \(\scsix(\A_{\Q})\), spherical
at infinity with parameter zero, and unramified at every \(p\notin\{37,q\}\),
such that
\[
               \Sat(\pi_p)=[r_6(\Frob_p)]\quad(p\ne 37,q)
               \qquad\text{in }\adsix(\C)/\text{conjugacy}.
\]
The same conclusions hold for infinitely many primes \(q\) satisfying
\eqref{hyp}, and also for \(q=4583\) by the construction in \sect{small}.
\end{theorem}

We normalize local reciprocity to send a uniformizer to arithmetic
Frobenius. Ellipticity here means finiteness of the centralizer.
In particular the image lies in no proper Levi subgroup. The
representation \(\pi\) works at all the indicated primes at once.
We make no assertion of uniqueness.

\subsection{What the first theorem leaves undetermined}

\thf{forced} gives a cuspidal representation of \(J\).
We learn its Hecke eigenvalues only after mapping them into \(E_8\).
Even if we identify the three-dimensional factor, two different \(E_6\)
classes can have the same image data. For instance an order-nineteen
element and its inverse are conjugate in \(E_8\), whose Weyl group
contains \(-1\). On our \(E_6\) factor the two classes are distinct
(\sect{separation}).

We vary the three-dimensional factor while leaving \(r_6\) fixed. Given
any finite list of primes we arrange that, at each prime where an
ambiguity could occur, six roots can be picked out individually among
the 240 roots of \(E_8\). Their values recover the missing information.
This costs a new ramified prime on the larger group. The key to passing
from a finite list to \emph{every} ordinary prime is that we can remove
this extra prime entirely from the level on \(E_6\).

\subsection{Relation to earlier work}\label{prior}

Kazhdan and Varshavsky \cite{KVD,KV} developed the local endoscopic
decomposition and the explicit transfer of the finite-group characters
we use. Lemaire and Mishra \cite[\S3.7]{LM} use a second stabilization
to isolate a contribution in a comparison of Hecke algebras.
For an integrality argument close to \eqref{congruence}, Takanashi
\cite[(30.2)--(30.3)]{Tak} obtains nonnegative integers
\((b(\sigma)\pm c(s,\sigma))/2\) by varying one real component.
This determines support and signs for a packet. Gan, Shin and Takanashi
\cite[Theorem~A]{GST} study cancellation between endoscopic terms in
the twisted setting of triality.

Here we use an absolute count on one proper endoscopic group to
force nonvanishing on another. The congruence applies to multiplicities
\emph{after} prescribing the complex Hecke eigenvalues. No lifting of a
modular eigensystem is involved. The subsequent variation of one factor
recovers the classes on the other. The same pair of simple factors
occurs in local exceptional theta correspondence
\cite[Theorem~A]{BGS}. Our argument uses ordinary stabilization over
\(\Q\) and cyclic base change and induction on general linear groups.

The proof uses normalized parabolic induction, Satake parameters
and ordinary endoscopy. Sections~\ref{dual}--\ref{vary}
construct the family of eigenvalues. Sections~\ref{mark}--\ref{global}
identify the two weighted sums and Sections~\ref{linear}--\ref{count}
evaluate the first, proving \thf{forced}. Sections~\ref{separation}--\ref{level}
deduce \thf{main} by recovering the \(E_6\) classes. The appendix
gives the two numerical examples.

\section{Why the two groups occur together}\label{dual}

The row and column weights will be independent characters of
one group of local choices. On the dual side we need two commuting
elements of order three fixed by the nine-cycle \(w\) of
\eqref{target}. Their centralizers must have types \(A_8\)
and \(E_6+A_2\).

\subsection{The common torus}

Use coordinates \(0,\ldots,8\) in the hyperplane of sum zero in
\(\R^9\), with its Euclidean metric. Put
\[
 v_I=\sum_{i\in I}e_i-\tfrac13\mathbf 1\quad (|I|=3),\qquad
 Y=\{y\in\Z^9:\textstyle\sum y_i=0\}+\Z v_{\{0,1,2\}}.
\]
The first summand is the \(A_8\) root lattice of determinant nine.
The index-three extension is even and unimodular. Its norm-two vectors
are the 72 differences \(e_i-e_j\) and the 168 roots \(\pm v_I\), giving
the \(E_8\) root system. Indeed each nonintegral coset has its shortest
vectors when the coordinates differ by at most one. We use \(Y\) for
both characters and cocharacters of the split maximal torus of \(G=E_8\)
and of its complex dual. The difference roots give the intermediate
isogeny type \(\SL_9/\mu_3\), since the index in the weight lattice is
also three.

In that complex subgroup put
\[
 a=[\zeta_9 I_9],\qquad b=[\operatorname{diag}(\zeta^j)_{j=0}^8],
 \qquad \zeta_9^3=\zeta .
\]
Square brackets here denote reduction by \(\mu_3\).
Both elements have order three and are fixed by \(w\) of
\eqref{target}. In the second case cycling the entries only changes the
lift by a scalar cube root of unity. They are independent since \(b\)
is noncentral in the subgroup. They generate all the fixed points
of \(w\) on the torus, since \(|\det(1-w)|=9\).

We claim that the centralizers of \(a,b\) in \(\wh G\) give the
inclusions of \(\wh H,\wh J\) in \sect{twogroups}, respectively.
Semisimple centralizers
in a simply connected semisimple group over \(\C\) are connected
\cite[\S2.8 and Remark~2.10]{St}. For the finite-order elements
here one can see this in the affine Weyl group. Represent the
element by a rational point modulo the cocharacter lattice. That
lattice is the coroot lattice, so the Weyl stabilizer lifts to the
point stabilizer in the affine Weyl group. It is generated by
reflections through walls containing the point. Their linear parts
are exactly the reflections in roots trivial on the element.
Thus the identity component accounts for the full Weyl stabilizer,
which gives connectedness by conjugacy of maximal tori.

The roots trivial on \(a\) are the differences. Those trivial on \(b\)
are the differences within each residue class modulo three, the signed
triples meeting all three classes and the six roots
\[
 \pm r_i,\qquad r_i=v_{\{i,i+3,i+6\}}\quad (0\le i<3).
\]
The \(r_i\) sum to zero and have pairwise inner products \(-1\).
They give an \(A_2\) perpendicular to the other \(18+54=72\) roots,
which have rank six and type \(E_6\). Thus
\[
 H=\SL_9/\mu_3,\qquad J=(\scsix\times\SL_3)/\mu_3 .
\]
For the second description the root lattice has determinant \(3\cdot3\).
The index-three extension to \(Y\) meets both discriminant factors
nontrivially on projection, since a generator in either alone has
nonintegral squared length (\(4/3\) or \(2/3\)). Hence the quotient is
by a diagonal central subgroup. The same description works on the dual
side. The choice of \(r_0,r_1\) as ordered simple roots fixes an orientation
of the small factor. In particular
\[
 \wh J\longrightarrow\adsix(\C)\times\PGL_3(\C)
\]
has specified projections. Take the direct split extensions of both dual
inclusions to \(L\)-groups. All Weil sections in the proof are fixed this way.

\subsection{The field and the image}\label{field}

The cyclic character of order nineteen will determine \(r_6\).
A second character of order \(\ell\) will serve two purposes. At
\(q\) it makes the inertia element regular by giving nontrivial
values to the six roots on which the first character is trivial.
We can also use it to identify those six roots individually
at primes where the \(E_6\) class could be ambiguous. We start with \(\ell=13\), \(h=3\) and impose
\begin{equation}\label{hyp}
\begin{gathered}
 q>37\text{ prime, inert in }K,\qquad
 q\equiv2\bmod3,\quad q\equiv4\bmod19,\quad q\equiv h\bmod\ell,\\
 \im\bigl(\oc_K^\times\longrightarrow\F_{q^9}^{\times}\bigr)
                 \subseteq(\F_{q^9}^\times)^{19\ell}.
\end{gathered}
\end{equation}
Here \(4\) has order nine modulo 19, and \(h\) has order three modulo
\(\ell\). These orbit lengths supply the nine- and three-dimensional
inductions. The last condition ensures that both residue characters
descend to ideals, and \(q\equiv2\bmod3\) makes every local unit a cube.
The appendix checks these conditions for \(647429\), proves
that \(K\) has class number one and explains how to weaken the last
condition.

There are infinitely many choices. Prescribe a generator on \(K\) and
the indicated cyclotomic actions on \(\mu_{3\cdot19\ell}\), possible by
disjoint conductors. Over the compositum adjoin \(19\ell\)-th roots of
the units of \(K\). The resulting extension is Galois over \(\Q\).
The base automorphism has order eighteen. Raise a lift to a power which
is zero modulo \(19\ell\) and one modulo eighteen. This gives an
order-eighteen lift since the kernel has exponent dividing \(19\ell\).
Chebotarev gives the required primes. For a unit its reduction has a
\(19\ell\)-th root in residue degree eighteen. Taking the norm to degree
nine shows that its square is a \(19\ell\)-th power, which suffices.

Let \(\sigma=\Frob_q(K/\Q)\). For \(d=19,\ell\) choose a surjective
homomorphism \(L_{q,d}:\F_{q^9}^{\times}\to(\F_d,+)\).
By \eqref{hyp} and the ray sequence, evaluation on a generator
gives a well-defined ideal character
\(\chi_d((x))=L_{q,d}(\bar x)\) for ideals prime to \(q\).
Applying \(\sigma\) to the ideal multiplies this value by
\(q\bmod d\), respectively \(4\) and \(h\).

We use additive notation for these characters. At an unramified
finite place a uniformizer has the value of its prime ideal. Since the
id\`ele character vanishes on principal id\`eles, its local
component on units at \(q\) is \(\chi_{d,q}=-L_{q,d}\)
after reduction. This sign applies also to the fixed quotient
of order nineteen.

The field cut out by \(\chi_{19}\) over \(K\) is \(M_{19}\).
The residue character is surjective, so inertia at \(q\) has order
nineteen. Since \(M_{19}/K\) is unramified elsewhere, the only
ramified primes over \(\Q\) are \(37\) and \(q\).
The equivariance gives normality over \(\Q\). A lift of \(\sigma\)
has ninth power fixed by fourth powering on the kernel, hence trivial.
All lifts are conjugate because \(4-1\) is invertible modulo nineteen.
This proves the presentation in \sect{statement}.

\begin{lemma}\label{elliptic}
The projection of \eqref{target} to \(\adsix\) is faithful on \(\Gamma_{19}\) and
has finite centralizer in \(\adsix(\C)\).
\end{lemma}
\begin{proof}
The determinant is one since the geometric sum is zero modulo 19 and
a nine-cycle is even. The only roots trivial on \(u\) are the six
\(A_2\) roots. Indeed the powers of 4 are distinct. If three of them
sum to zero, divide by the first. In the subgroup
\(\{1,4,16,7,9,17,11,6,5\}\) of \(\F_{19}^\times\) the only
two distinct entries other than 1 that sum to \(-1\) are 7 and 11. The indices therefore
differ by multiples of three.

The order-nineteen element is trivial on the adjoint \(A_2\) factor
and regular on the other. Its centralizer on the adjoint \(E_6\)
factor is a torus. Indeed commuting elements preserve the unique
order-nineteen lift to the simply connected cover, where connectedness
applies. On this torus \(w\) acts with characteristic polynomial
\(\Phi_9\), since the characteristic polynomial on the whole space
is \(\Phi_9\Phi_3\) and the small plane accounts for \(\Phi_3\).
Thus its image has order nine and the fixed torus points form a finite
group. This proves both assertions.
\end{proof}

\section{Varying the three-dimensional factor}\label{vary}

Fix the character of order nineteen. We will apply \thf{forced}
several times with different characters of order \(\ell\).
Why vary the character? Any one choice is trivial at infinitely
many primes, including those splitting completely in its field.
At such a prime we could lose the distinction between the two
classes in \sect{separation}.

Let \(F\) be a finite set of primes outside \(37,q\), as large
as we please. It is enough to arrange this distinction at the
primes in \(F\) split in the cubic subfield \(K_3\) of \(K\).
There Frobenius acts trivially on the cyclic group of order
\(\ell\), so we can prescribe a nonzero component in that group.
At the other primes in \(F\), Frobenius generates \(\Gal(K/\Q)\)
and the order-nine calculation of \sect{nine} will suffice.
The price of treating the whole set \(F\) at once is one new
ramified prime \(s\).

\begin{proposition}\label{varychar}
One can replace \(\chi_\ell\) by an \(h\)-eigencharacter
\(\chi'_\ell\) of modulus \(qs\oc_K\), for one prime \(s>37\)
outside \(F\cup\{q\}\), such that
\begin{enumerate}
\item its inertia character at \(q\) is unchanged,
\item \(s\equiv2\bmod3\), \(s\) splits completely in \(M_{19}K(\mu_\ell)\),
and every prime over \(s\) has full inertia of order \(\ell\) in
the extension over \(K\) cut out by \(\chi'_\ell\),
\item \(\chi'_\ell(\mathfrak p)\ne0\) for every prime of \(K\) above
each \(p\in F\) split in \(K_3\).
\end{enumerate}
\end{proposition}
\begin{proof}
Choose a generator for each prime ideal in part 3.
We can prescribe their \(\ell\)-th power residue symbols independently
at one prime over \(s\), and require trivial symbols on all units.
Indeed the generators are independent modulo units and \(\ell\)-th
powers over \(K(\mu_\ell)\), by taking valuations. Even if
\(p=\ell\), the ramification indices divide \(\ell-1\). Adjoin
\(\ell\)-th roots of all these generators and of generators of the unit
group. This Kummer extension is normal over \(\Q\), since conjugation
changes the generators only by units and permutations. Its degree over
\(K(\mu_\ell)\) is a power of \(\ell\), whereas adjoining \(M_{19}\)
and \(\mu_3\) has degree dividing 38. The nontrivial action on
\(\mu_3\) is available since the other base fields are unramified
at three. Apply Chebotarev to the combined prescription, choosing a
prime above \(s\) to select the specified member of the conjugacy class.

Let \(L_s\) be the additive residue symbol at the chosen prime of \(K\)
above \(s\), using the chosen identification of \(\mu_\ell\) with
\(\F_\ell\). For an ideal prime to \(s\) put
\begin{equation}\label{aux}
       \psi((x))=\sum_{j=0}^{8} h^{-j} L_s(\sigma^j x).
\end{equation}
This is well defined because of the condition on units, and applying
\(\sigma\) multiplies it by \(h\). Each of the nine residue coordinates
at \(s\) has nonzero coefficient. The Chinese remainder theorem gives
full inertia at each one.

For a prime in part 3 the orbit of its chosen ideal has length nine or
three. In the first case the coefficient of its own symbol is one.
In the second, the terms \(j=0,3,6\) give coefficient three. Thus on
each orbit we may prescribe one value avoiding
\(-\chi_\ell(\mathfrak p)\). Equivariance gives the other nonvanishings.
Taking \(\chi'_\ell=\chi_\ell+\psi\) proves the proposition.
\end{proof}

\subsection{One monomial representation and its projections}\label{mono}

Put \(m=19\ell\). Let \(M/K\) be cut out by the pair
\((\chi_{19},\chi'_\ell)\), using the Chinese remainder identification
with \(C_m=\Z/m\Z\). Inertia at \(q\) already maps onto \(C_m\).
As before,
\[
           \Gal(M/\Q)= C_m\rtimes C_9,\qquad wzw^{-1}=z^q
\]
for a generator \(z\) of \(C_m\) mapping to the fixed \(u\) over \(K\)
in \(M_{19}\). Here \(q-1\) is invertible modulo \(m\).
Give \(z\) the diagonal entries \(\zeta_m^{q^j}\) and use the cycle
in \eqref{target} for \(w\). Choose the primitive root so the
restriction to the order-nineteen subgroup agrees with the fixed
character, via projection to \(\Gal(M_{19}/K)\). This determinant-one
representation \(R_9\) is induced from a character of \(K\) with nine
distinct conjugates. Denote its image in \(\wh G\) by \(R\). It lies in
both \(\wh H\) and \(\wh J\).

On the order-\(\ell\) subgroup the exponents are proportional to
\(h^j\). Same-residue differences and triples meeting all three
residues have value zero. The other triples have either three equal
entries or two equal and a third different, so their sums are nonzero
by \(1+h+h^2=0\), \(\ell>7\). Thus the zero roots are exactly the
\(E_6\) subsystem. This proves two facts. First, inertia at \(q\)
is regular in \(\wh G\), by \lrf{elliptic} and the disjoint zero
sets. Second, the projection to \(\adsix\) is the \emph{fixed}
representation \(r_6\), independently of \(F\) and \(s\).

The projection to \(\PGL_3\) has a determinant-one lift \(R_3\).
The cyclic group of order \(\ell\) has a unique lift of the same order
on its generator, and \(w\) acts on the plane of the \(r_i\) by a
three-cycle. A monomial three-cycle in \(\PGL_3\) is diagonally
conjugate to the class of a permutation matrix. Lift it by that matrix.
Conjugation acts on the order-\(\ell\) lift by the required power,
by uniqueness. The three eigencharacters form a full orbit, so \(R_3\)
is induced from a character of \(K_3\).

\subsection{The places used in the proof}\label{places}

At \(q\) the decomposition group is the entire group. At \(37\)
inertia maps isomorphically onto a complement of order nine, since
\(M/K\) is unramified there. Its normalizer is itself, so this is
the full decomposition group. The uniformizer 37 has trivial image,
being a norm from the local cyclotomic extension by \(1-\zeta_{37}\).
At \(s\) the decomposition group is exactly the inertia group of
order \(\ell\), since \(s\) splits in \(M_{19}\). Adjust a uniformizer
by a unit so it has trivial image there too. These choices apply to
all characters at each of the two places. At infinity the image is
trivial since the group has odd order.

Call primes outside \(q,37,s\) ordinary for this choice of \(s\).
For the rest of the proof of \thf{forced}, fix this entire
construction, including \(s\). The prescribed data on \(G\) are
the classes \(c_p=[R(\Frob_p)]\) at ordinary primes, spherical
parameter zero at infinity and the two split principal series
given by the cyclic images at 37 and \(s\). These data are the
same in every cell of the square. Only the marking at \(q\) varies.

\section{Selecting a single endoscopic group at \texorpdfstring{\(q\)}{q}}\label{mark}

The rows and columns of \sect{opening} will select stable traces on
\(H\) and \(J\). A stable trace is itself defined by subtracting
other endoscopic contributions. A second projection makes these
terms vanish, so we can count actual cusp forms.

\subsection{The nine markings}

Let \(T\) be the unramified torus with cocharacter lattice \(Y\)
and Frobenius the nine-cycle \(w\). It is elliptic, since \(w\) has
no fixed direction. It embeds at a hyperspecial vertex in each of
\(G,H,J\), by the rational tori in the reductive quotients and
unramified lifting \cite[Lemma~2.2.2]{KV}. Indeed \(w\) belongs to
both centralizer Weyl groups since it fixes \(a,b\).
Choose the embeddings using the common identification over the
unramified splitting field. Work throughout with \emph{marked}
embeddings, that is, with the map from this particular \(T\) as part
of the data.

Let \(\theta\) be the depth-zero character of \(T(\Q_q)\) given by
the tame inertia of \(R\). Over the unramified degree-nine
splitting field we use the actual local characters on units
under reciprocity, with the sign of \sect{field}.
The dual torus element \(t\) is the image of the chosen generator
of the order-\(m\) inertia quotient and satisfies \(w(t)=t^q\).
Equivalently, the finite torus character is specified by its
pullback under the norm from the splitting field. Fix this
identification on the common torus so that the linear factors
give the inertia lists of \(R_9,R_3\). These lists are unchanged
by the auxiliary variation in \prf{varychar}. The inverse
\(\theta^{-1}\) in the test below has a separate purpose. Character
orthogonality uses it to count occurrences of the type for \(\theta\).

Fix a hyperspecial reference \(j_*\) in \(G\). Assign to a stably
conjugate \(j_d\) the invariant \(d=\operatorname{inv}(j_*,j_d)\).
The rational conjugacy classes in this stable class are parametrized by
\begin{equation}\label{dgroup}
 D=H^1(\Q_q,T)=Y/(1-w)Y,\qquad D^\vee=\wh T^w=\langle a,b\rangle .
\end{equation}
Indeed the cocycle of a conjugator takes values in the torus, and the
classes that occur are the kernel of the map to \(H^1(\Q_q,G)\),
trivial as a pointed target by local vanishing for simply connected
groups. The coinvariant description follows by Tate--Nakayama duality, since the
norm on \(Y\) is zero. The two independent elements already exhibited
give \(D\simeq\F_3^2\). Dividing by automorphisms of \(T\) would lose
the labels to which we apply orthogonality.

At the vertex of \(j_d\) let \(K_d\) denote the connected parahoric
and let \(f_d\) be the measure
\begin{equation}\label{fd}
 f_d=\mathbf1_{K_d}R_{\bar j_d,\theta^{-1}}\,
                      \frac{dg}{\vol_{dg}(K_d)} .
\end{equation}
Here \(R_{\bar j_d,\theta^{-1}}\) is the inflated Deligne--Lusztig
character of the reductive quotient, evaluated using the reduction
of the torus embedding. We keep track of measures because these
parahorics need not all have the same volume.

\begin{lemma}\label{kill}
The trace of \(f_d\) on an irreducible admissible representation is
an integer. Its operator on every proper parabolic induction is zero.
The assertions hold also for the corresponding hyperspecial types on
\(H,J\) and their rational adjoint translates.
\end{lemma}

\begin{proof}
The affine Frobenius on the apartment has exactly one fixed point.
In \(G\) it preserves types, so the vertices of the minimal facet
containing that point are fixed. Thus it is a vertex. The torus
reduces to an elliptic torus. Its character has trivial Weyl stabilizer
even in the ambient group, since its dual element is regular and has
connected centralizer. The rational Weyl group in the quotient acts
through this Weyl group, by lifting the marked torus. The finite
character is therefore irreducible cuspidal up to sign
\cite[\S\S5,8]{DL}. The sign is positive here since the split
rank of the quotient is eight and that of the torus zero.
Compact character orthogonality gives the multiplicity on the
space of pro-unipotent radical invariants, with no character degree
factor.

These are depth-zero cuspidal types
\cite[\S\S4.3--4.5]{DR}. To see the operator vanishing, restrict a
proper parabolic induction to the parahoric. For each double coset,
put the vertex and the corresponding parabolic direction at infinity
in an apartment. The root groups of positive pairing with the direction
in the vertex quotient lift to the inducing unipotent radical. They
generate the radical of a proper parabolic of the quotient, since the
vertex roots span and the direction is nonzero. Thus this radical acts
trivially on the inducing data, whereas the finite cuspidal type has
no such invariants. Frobenius reciprocity on each coset proves absence
of the type. The operator consequently vanishes also on subquotients.
For hyperspecial vertices this follows directly from Iwasawa
decomposition.
\end{proof}

\subsection{The first projection}

The two elements of \sect{dual} determine the coordinates of a
marking \(d\) by
\[
    \langle d,a\rangle=\zeta^i,\qquad
    \langle d,b\rangle=\zeta^j,\qquad i,j\in\{0,1,2\}.
\]
By \eqref{dgroup} each cell \((i,j)\) gets exactly one marking.
Weighting by \(a\) gives a constant weight along each row.
Weighting by \(b\) gives a constant weight down each column.
For either choice \(\kappa\), form the \emph{average}
\[
             f_q^\kappa=\frac{1}{9}\sum_{d\in D}
                    \langle d,\kappa\rangle f_d .
\]
We use ordinary endoscopy. All local measures on matching centralizer
tori are transported to each other.

\begin{proposition}\label{project}
For \(\kappa=a\) or \(b\), only the split datum \(X=H\) or \(J\),
respectively, survives transfer of \(f_q^\kappa\) among global elliptic
endoscopic data of \(G\). On \(X\) its transfer is one hyperspecial
type measure for the compatible marking in the split reference
normalization.
\end{proposition}

\begin{proof}
Apply Kazhdan--Varshavsky \cite[\S\S2.2.2--2.2.6]{KV}. The residue
hypotheses hold since \(q>30\). Ramified endoscopic groups get zero.
In the unramified case the transfer of a single input is a sum over
compatible embeddings into the chosen target hyperspecial quotient.
The measure convention in \cite[\S2.2.4(a)]{KV} puts mass one on
the actual input parahoric and on the target hyperspecial, exactly
\eqref{fd}. For an output embedding let \(\lambda\in\wh T^w\)
be the defining element transported to the abstract torus.
With the two reference source embeddings equal, the moving pair in
\cite[\S1.2.6(iii)]{KV} is \((j_d,j_*)\), in that order. Its
coefficient is \(\langle d,\lambda\rangle^{-1}\).
Hence the output coefficient after averaging is
\[
       \frac19\sum_{d\in D}\langle d,\kappa\lambda^{-1}\rangle
                 =\mathbf1_{\lambda=\kappa}.
\]
In particular the identity datum has zero stable transfer.

For \(\lambda=\kappa\), transporters differ by the centralizer of
\(\kappa\), which is connected. The stabilizer in the ambient Weyl
group is therefore exactly the centralizer Weyl group. This gives
one stable class of marked embeddings, present since \(w\) lies
in this group. There is just one finite conjugacy class at the
reference hyperspecial by \cite[Lemma~2.2.2]{KV}.

Finally the defining relation for a global datum
\cite[(27.9)]{Arthur} forces every Weil lift to centralize the
element itself, since \(Z(\wh G)=1\). Its image contains the entire
connected centralizer and surjects onto the Weil group. Hence the
image is the product and the direct section is available. This
excludes any other global form split just at \(q\).
\end{proof}

\subsection{The second projection}\label{second}

We weighted nine markings by a nontrivial character on \(G\).
On the smaller group we give equal weights to three markings.

On \(X=H,J\) let \(Q_X\subset Y\subset P_X\) be the coroot,
cocharacter and adjoint cocharacter lattices. The reflection
formula gives \((1-w)P_X\subseteq Q_X\), with equality since
\(\det(1-w)=9=[P_X:Q_X]\). The subgroup \(B_X=Q_X/(1-w)Y\)
of \(D\) has order three and annihilator \(Z(\wh X)\), by duality
with \(Y/Q_X\). Its elements vanish in adjoint torus cohomology
because \(Q_X=(1-w)P_X\). Thus the conjugator for each can be
adjusted by the adjoint torus to a rational adjoint element.
This gives three adjoint translates of the reference hyperspecial
marking. Write \(f_q^X\) for the average of their type measures.

\begin{lemma}\label{average}
In a stable distribution on \(X\) we may replace the output of
\prf{project} by \(f_q^X\). With this replacement every proper
endoscopic transfer from \(X\) vanishes.
\end{lemma}
\begin{proof}
For the identity datum the transfer formula just used gives the
same stable orbital integrals at all three markings. For a proper
unramified datum the transported element is noncentral. Its
pairing on \(B_X\) is nontrivial, so each sum is zero. Ramified
data again give zero. In this application the locally trivial
central cocycle of a global datum is trivial by Chebotarev, since
the dual center is finite and constant. A central defining element
could only give the identity datum.

For vanishing we can use the unramified local auxiliary embedding
of \cite[\S2.2.4(b)]{KV}. A change to global auxiliary data, including
a \(z\)-pair, does not affect this conclusion. On a matching strongly
regular class the transfer is a scalar times the same weighted
orbital sum on the source stable class
\cite[\S\S1.2.9,1.3.2]{KV}. The argument requires no assertion
of connectedness for further centralizers in \(\wh X\).
\end{proof}

\section{Two split places and the length of a translation}\label{translations}

At \(37\) and \(s\) inertia fixes the inducing character only on units.
We also need its uniformizer values and its exact multiplicity.
Varying a translation in an open Weyl chamber will reveal these
values as frequencies of a finite exponential sum. The compact
level must stay fixed as the translation grows.

\subsection{Which length enters the transfer?}\label{length}

For \(X=G,H,J\) the translation length is
\[
 L_X(\nu)=\sum_{\alpha\in\Phi_X^+}|\langle\alpha,\nu\rangle|.
\]
It equals \(2\langle\rho_X,\nu\rangle\) in the dominant chamber
of \(X\), where \(\rho_X\) is the half-sum of its positive roots.

The unnumbered lemma in Lemaire--Mishra \cite[v3, \S2.1, p.~55]{LM}
asserts \(\ell'(t_{w(\nu)})=\ell'(t_\nu)\) for \(w\) in the ambient
Weyl group. This is false for a fixed endoscopic root system.
Transport of structure in the proof gives
\(L_{w\Phi_X}(w\nu)=L_{\Phi_X}(\nu)\), which moves the root
system too. Already in \(A_2\), keep \(\pm(e_1-e_2)\) fixed and
swap the last two coordinates of \((2,0,-2)\). The length changes
from two to four.

For our \(A_8\) one can take a depth-zero torus character at 37
with dual image generated by \(a\), since \(3\mid36\). Reflection
\(\tau\) in \(v_{\{0,1,2\}}\) subtracts \(21v_{\{0,1,2\}}\) from the
regular cocharacter below.
\[
\begin{aligned}
 \nu  &=(3,6,12,24,48,96,192,384,-765),\\
 \tau\nu &=(-11,-8,-2,31,55,103,199,391,-758).
\end{aligned}
\]
The ambient length stays \(42\,888\). Summing the absolute
pairwise differences for the fixed \(A_8\) gives
\begin{equation}\label{badlength}
              L_H(\nu)=10\,758,\qquad L_H(\tau\nu)=11\,010 .
\end{equation}
Returning \(\tau\nu\) to the dominant \(H\)-chamber preserves
the second number. Using the first length in both chambers would
miss a factor \(k^{126}\) over a residue field of size \(k\).
We normalize each chamber separately and prove the local
formulas directly. Compare the unscaled functions of Haines
\cite[\S\S8.1, 8.3, (8.5.2)]{Haines}. The archive's
\texttt{checks/verify.py} reproduces \eqref{badlength}.

\subsection{Orbital integrals at fixed level}

Work over a local field of residue cardinality \(k\), here \(37\) or
\(s\). For the common split torus put \(T_0=T_{\rm sp}(\oc)\), with \(\oc\) the local integers.
Let \(I\) be the Iwahori for the positive Borel \(B=T_{\rm sp}U\),
\(I^+\) its pro-unipotent radical and \(T_1=T_0\cap I^+\).
Use Haar measures giving \(I,T_0\) volume one. These conventions
specify the measures represented by the densities below.
For a strictly dominant cocharacter \(\nu\) put
\(t=\nu(\varpi)\), \(a_X=\langle\rho_X,\nu\rangle\). Thus \(t\)
contracts \(U\). For a character \(\beta\) of \(T_0/T_1\) use
the function supported on the \(I\)-conjugates of \(tT_0\) given by
\begin{equation}\label{tube}
       f^X_{\nu,\beta}(i^{-1}tui)= k^{-a_X}\beta(u)^{-1}
                 \qquad(i\in I,\ u\in T_0).
\end{equation}

\begin{lemma}\label{orbital}
The function in \eqref{tube} is bi-\(I^+\)-invariant and its
normalized orbital integral at \(tu\) is \(\beta(u)^{-1}\).
For \(\nu\) strictly \(G\)-dominant and \(X=H,J\), a transfer
of the \(G\)-function is
\begin{equation}\label{chambers}
          \sum_{\gamma\in W_X\backslash W_G}
                         f^X_{\gamma\nu,\gamma\beta},
\end{equation}
where each representative takes the open \(G\)-chamber into
the positive \(X\)-chamber. In particular the exponent in its
summand is \(-L_X(\gamma\nu)/2\).
\end{lemma}
\begin{proof}
The valuation of \(tu\) is regular, so a Weyl element carrying
it to the same valuation is the identity. A conjugator taking
\(tu\) into the support belongs to \(T_{\rm sp}I\), and the
unit \(u\) in \eqref{tube} is unambiguous. The quotient volume
of this transporter is one. The absolute Weyl discriminant has
square root \(k^{a_X}\), by pairing the positive and negative roots.
This cancels exactly the scale in \eqref{tube}.

For bi-invariance set \(K'=I^+\). Fix a representative \(u\) modulo
\(T_1\). Consider
\[
 (T_1\backslash K')\times T_1\ \longrightarrow\ K'tuK',
              \qquad(i,z)\longmapsto i^{-1}tuz i .
\]
The same regularity gives injectivity. In root directions the
absolute Jacobian is \(\prod_{\alpha}|1-\alpha(tuz)|=k^{2a_X}\)
and on the torus coordinate it is one. Thus the compact image
has volume \(k^{2a_X}\vol(K')\), with the \(T_1\) measures
cancelling. By Iwahori decomposition,
\([K':K'\cap tK't^{-1}]=k^{2a_X}\), since just the positive
root subgroups lose index. So the volumes agree. A nonempty open
complement would have positive measure. This proves surjectivity.
As \(I=T_0K'\), the support is the disjoint union of these double
cosets, with the asserted constant values.

Matching elements are split regular. Each stable class in question
is a single rational class by Hilbert 90 for the split torus.
Its ambient Weyl orbit breaks into the target orbits indexed in
\eqref{chambers}. The split transfer factor on normalized orbital
integrals is one for the direct section and compatible splittings
(see \sect{normalization}). Applying the first calculation in
each target chamber gives exactly the required value, with zero
on all other classes. No further Weyl factor occurs.
\end{proof}

\subsection{What a translation measures}

For a smooth admissible representation \(V\) of finite length write
\(V_U\) for ordinary coinvariants and \(r_B V=\delta_B^{-1/2} V_U\)
for the normalized Jacquet module.

\begin{lemma}\label{jacquet}
With the measures above,
\[
 \tr V(f^X_{\nu,\beta})=
    \sum_{\mu|_{T_0}=\beta}[r_B V:\mu]\,\mu(\nu(\varpi)),
\]
where the multiplicities are taken in the semisimplification.
\end{lemma}
\begin{proof}
Let \(e\) be the probability projector of \(K'=I^+\),
and \(A_t=e V(t)\) on \(V^{K'}\).
Each probability double coset at \(tu\) acts by \(eV(tu)e\).
Since \(\vol(K')=1/|T_0/T_1|\), the volume calculation gives
the following operator on the invariant space
\[
      k^{a_X} A_t\,\frac{1}{|T_0/T_1|}
                   \sum_{u\bmod T_1}\beta(u)^{-1}V(u).
\]
The sum divided by \(|T_0/T_1|\) is the commuting angular projector. On the
kernel of \(e\) the original test acts by zero.

We check directly the map \(p:V^{K'}\to(V_U)^{T_1}\).
For \(v\in V^{K'}\), \(V(t)v\) is fixed by \(T_1\) and by
\(\bar U\cap K'\), where \(\bar U\) is opposite to \(U\).
Writing the averaging operator in order \(U,T,\bar U\) leaves only
averaging over \(U_0=U\cap K'\). Thus \(p A_t=t p\).
By nesting of \(t^n U_0 t^{-n}\) one has
\(A_t^n v=eV(t^n)v\). If \(p(v)=0\), write \(v\) as a finite
sum of differences \(V(u_i)v_i-v_i\), \(u_i\in U\).
For large \(n\) all the \(u_i\) belong to \(t^{-n}U_0t^n\).
Averaging over this compact group kills \(v\), so \(A_t^n v=0\).
The kernel contributes zero trace even after angular projection.

Conversely lift a \(T_1\)-invariant coinvariant and average its
lift over \(T_1\). A high positive power of \(t\) makes the lift
fixed by \(\bar U\cap K'\), by smoothness. Applying \(e\) now
puts that translate of the coinvariant in the image of \(p\).
This finite-dimensional image is stable under the invertible
action of \(t\), hence under its inverse. This proves surjectivity.
Finally \(k^{a_X}=\delta_B^{-1/2}(t)\). Passing to a composition
series gives the formula even for a nonsemisimple Jacquet module.
\end{proof}

For a full normalized Borel induction the geometric lemma
\cite[\S2.12]{BZ} gives one term per Weyl element, including repetitions. If its inducing
character on the common torus agrees up to \(W_G\) with the one
being tested, the sum over all chambers in \eqref{chambers} counts
each ambient Weyl element giving that agreement once. We use this
observation on a \emph{full} induction. An irreducible constituent
of a reducible induction can have a smaller trace.

\section{An identity of ordinary cuspidal traces}\label{global}

\subsection{The global scalar}\label{normalization}

We change the weights on the square at \(q\) and keep every
other test on \(G\) fixed. First we determine the global scalar.

For the discrete part of archimedean spectral norm zero we use
Arthur's ordinary stabilization
\cite[Corollary~29.10, (29.29)]{Arthur},
\[
 I^G_{0,\mathrm{disc}}(f)
      =\sum_{X\in\mathcal E_{\mathrm{ell}}(G)}
                  \iota(G,X)\,\wh S^X_{0,\mathrm{disc}}(f^X).
\]
See also \cite[Global Theorem~2 and \S10]{AIII} and
\cite[\S2]{AE} for the fundamental lemma inputs. Use the norm from
the common Cartan. These groups are semisimple. In the real
\(K\)-group formulation extend the test by zero off the split
component, as in the discussion preceding the cited corollary.

Take \(f_q^\kappa\) at \(q\), for \(\kappa=a,b\).
By \prf{project} only \(X=H,J\), respectively, contributes.
Within the stable distribution replace the \(q\)-factor by \(f_q^X\).
Applying the same formula to \(X\) now leaves only its identity
datum by \lrf{average}, with coefficient one. Thus the stable
distribution in this calculation equals \(I^X_{0,\mathrm{disc}}\)
on the new test. Both invariant distributions are ordinary sums
of cuspidal traces. In fact the proper Levi terms in
\cite[(21.19)]{Arthur} compose an intertwiner with an induced operator
which is already zero by \lrf{kill}. The residual spectrum from
proper induction is excluded by the same lemma. There is no
assumption here on the multiplicity of a member of an exceptional
packet.

For both surviving data we have
\begin{equation}\label{iota}
                         \iota(G,X)=\frac13 .
\end{equation}
Indeed the relative Tamagawa numbers in Kottwitz's formula
\cite[(5.1.1), \S\S7.5, 8.1, Theorem~8.3.1]{Kot}
are 1 for \(G\) and 3 for \(X\). The split dual centers have
these orders and locally trivial first cohomology of a constant
finite group vanishes by Chebotarev. A self-equivalence of the
datum must fix the defining element up to the ambient center and
the connected centralizer of the image
\cite[(27.9) and the following equivalence condition]{Arthur}.
Both corrections are trivial. The centralizer of the element is
connected, so the automorphism is inner. Inversion can identify
two descriptions of a datum, but gives no factor of two in
\eqref{iota}.

Here the absolute scale of the transferred tests matters.
Use compatible split pinnings, the direct Weil sections and matching
Haar measures on centralizer tori. To check the product of the
normalizations, evaluate on a common split rational strongly regular
pair, independently of test supports. In
\cite[(4.1), Lemma~4.3 and the remark after Lemma~7.1]{AI}
the twisting cochain and conjugator can be taken trivial. Locally
the splitting invariant on the split torus is trivial, the split
character data can be trivial and the direct section contributes
no character. The base pair in \cite[\S\S1.2.6--1.2.9]{KV} has
identical source embeddings. The virtual difference of the two
split Cartan modules for Whittaker normalization is zero. With raw
orbital integrals the remaining factor is
\(|D_G(t)|_v^{1/2}/|D_X(t)|_v^{1/2}\), of product one. With
normalized integrals it has been absorbed. This identifies the
product with the global normalization, since the scalar comparing
two local choices is independent of the matching pair.
We use classical untwisted transfer throughout, with the same
reciprocity convention for all pairs \cite[\S\S4--5]{KS}.
A residual phase of modulus one would suffice below.

\subsection{Spherical tests}

At ordinary finite places we use the spherical fundamental lemma
for the full algebra with hyperspecial probability units. It
restricts Satake polynomials along the direct dual inclusion.
This is the characteristic-zero theorem, including the places 2
and 3. For the reduction to units see \cite[\S\S4--6]{Hales},
and for the scope of the results of Ng\^o, Waldspurger and Hales
see \cite[p.~80]{LM} and \cite[\S1]{CCH}. The large residue
characteristic assumption in \prf{project} is used only at \(q\).

At infinity restrict the spherical transform from the common
Cartan modulo \(W_G\) to the Cartan modulo \(W_X\). By spherical
Paley--Wiener it has a compactly supported spherical inverse.
To check transfer, use the converse direction of Shelstad's
tempered transfer theorem \cite[Theorem~5.1]{ShelII}.
A tempered parameter gives a spherical constituent precisely
when it is trivial on the compact kernel of the Weil norm,
in its dual group coordinate. The direct split inclusion preserves
and detects this property. Such a parameter comes from a unitary
unramified torus character. Its image has torus closure, hence
connected centralizer. The component pairing is trivial and the
spherical line contributes once with coefficient one in Whittaker
normalization \cite[\S11]{ShelIII}. All other tempered packet
tests give zero on both sides. If a \(z\)-pair is used, push out the
simply connected covering by the inclusion of \(\mu_3\) in \(\Gm\).
The direct section gives trivial auxiliary character and one works
modulo the split central torus, using Hilbert 90 on points.
This verifies the required identities on stable tempered characters.
The spherical transform equality extends holomorphically, so it
also applies when excluding nontempered spherical competitors.

\subsection{Selecting the global data once}\label{filter}

We need a single choice of spherical tests before we take either
weighted sum. Otherwise the rows and columns might refer to
different spectra.

At \(v=37,s\) let \(\beta_v\) be the compact character determined
by inertia on a split torus, as in \sect{places}. Use the two
independently varying translations of \eqref{tube} and their
transfers \eqref{chambers}. By \lrf{orbital} the levels are
fixed. We need one more group in our finite lists, namely
\(P=\PGL_9\), to count the \(H\) side. Its dual maps by
\(\SL_9\to\wh H\to\wh G\).
At \(q\) take the pro-unipotent radicals of all parahorics used
on each group, including the three projected hyperspecial choices
on \(P\). At \(37,s\) use the pro-unipotent Iwahoris, elsewhere
the hyperspecials and at infinity the spherical type.

For fixed \(s\) and spectral norm zero, each such list of
cuspidal representations is finite. The real parts of unitary
spherical parameters are bounded by the convex hull of the Weyl
orbit of \(\rho\), and the imaginary norm is fixed. Thus the
Laplace eigenvalue is bounded and we use discreteness with finite
multiplicities of the cuspidal spectrum at fixed level
\cite[\S22, (22.5)]{Arthur}. Finitely many levels suffice, or one
may take their intersection.

Map the lists for all four groups into the same \(G\) parameter
space. For each unwanted image choose one ordinary prime at which
it differs from the prescribed tuple, or use the real place if
its spherical orbit differs there. Invariant Laurent polynomials
separate the finite orbits at a finite place. At infinity multiply
an invariant Paley--Wiener transform nonzero at zero by an invariant
polynomial killing the other real orbits and normalize. In this
way a single product of spherical tests, with only finitely many
nonunit factors, acts on the spherical lines by one at the required
image and zero at every other listed image. In particular all
ordinary classes are specified, even though we used only a finite
product. We do not use strong multiplicity one on \(G,H\) or \(J\).

\subsection{Extracting the constant exponential}\label{extract}

The resulting trace identities hold for every pair of strictly
dominant translations. By \lrf{jacquet} both sides are finite sums
of characters of \(Y\times Y\) evaluated in this product of open
chambers. The chamber maps are isomorphisms of the full lattices.
Distinct characters remain independent there. Indeed for each
competitor choose a lattice increment on which its value differs
from that of the desired character. Apply translation by that
increment minus the competitor's value, taking the product of
these operators. Its finite evaluation grid may be placed deep
inside the cones. This argument also separates torsion characters.
Using just one ray, or restricting to an index-three sublattice,
could retain false constant terms.

Take the coefficient trivial on both uniformizer lattices. On \(G\)
this prescribes the normalized induction from the character
\(\beta_v\) extended by one on the uniformizer. Indeed a Jacquet
composition factor fixes the cuspidal support. The induction is
unitary, and its stabilizer is the Weyl group of the centralizer
of the inertia element. Connectedness in \(\wh G\) makes this the
group generated by the reflections on whose coroots the full
character is trivial. Thus the induction is irreducible by
Keys \cite[Ch.~I, \S3, Theorems~1--2]{Keys}.
Its Jacquet multiplicity at the specified character is the
stabilizer order \(c_v\), by the geometric lemma.

The following table records the local factors. The last two
columns concern the full induction on \(H\) from the linear
parameter, which we will use in \sect{count}.
\begin{center}
\begin{tabular}{@{}ccrrr@{}}
\toprule
Place & Trivial roots in \(G\) & \(c_v\) & \(W_H\)-stabilizer
   & Matching chambers\\
\midrule
\(37\)& \(A_2^3+A_1\) &432 &3 &144\\
\(s\)& \(E_6\) &51\,840 &216 &240\\
\bottomrule
\end{tabular}
\end{center}
At 37 the nine entries are all ninth roots once. A difference never
vanishes, and the triples of sum zero modulo nine give the twenty
roots described in \sect{nine}. The three scalar shifts by cube
roots give the stabilizer in \(W_H\). At \(s\) the three distinct
entries of order \(\ell\) occur three times each. There are
\((3!)^3\) stabilizing permutations and no extra scalar shifts.
The last column is the ratio of the preceding two orders.

Write \(C=c_{37}c_s=22\,394\,880\). We can now give the exact
definition of the entries on the first page. For the marking \(d\)
in cell \((i,j)\), put
\[
       m_{ij}=m(d)=\sum_{\pi}
       m_{\mathrm{cusp}}(\pi)\,\tr\pi_q(f_d).
\]
The sum is over cuspidal representations of \(G(\A_\Q)\) with
the prescribed components of \sect{places} away from \(q\),
including both specified irreducible inductions.
Here \(m_{\mathrm{cusp}}(\pi)\) is the ordinary automorphic
multiplicity. The entries are integers by \lrf{kill}.
The spherical lines contribute once each. The two split places
contribute \(C\) to the trace, independently of \(d\).

On \(X=H,J\) let \(T_X\) denote the simultaneous constant
coefficient with the three-marking average, the transferred
spherical tests and both chamber sums. The preceding calculations
give the following comparison.
\begin{proposition}\label{trace}
For \((\kappa,X)=(a,H),(b,J)\) the ordinary cuspidal traces satisfy
\[
                   \frac{C}{9}|S_\kappa|=\frac13 |T_X|,
 \qquad S_\kappa=\sum_{d\in D}\langle d,\kappa\rangle m(d).
\]
If \(T_X\ne0\), there is an \(X\) cusp with the prescribed ordinary
images and spherical real parameter zero, a selected \(q\)-type
and normalized Jacquet characters at \(37,s\) in the specified
\(W_G\)-orbits, including their uniformizer values.
\end{proposition}
We can now see exactly how much we need to compute. To get
\(|S_a|=1\) we need \(|T_H|=C/3\). Once we have this equality,
\eqref{congruence} gives \(S_b\ne0\), hence \(T_J\ne0\). We need
no formula for individual multiplicities on \(J\), since at least
one cuspidal summand must then survive all the tests.

\section{Recognizing the linear representations}\label{linear}

Could a second linear cusp give the same \(E_8\) classes and
change the count on \(H\)? We show that the classes and the
inertia at \(q\) determine the linear cusp up to a character.
We will use the same argument twice. In degree nine it lets us
count the \(H\) contribution. In degree three it identifies the
factor we must separate from \(E_6\) after the nonvanishing argument.

Let \(\Pi_9,\Pi_3\) be the automorphic inductions of the characters
giving \(R_9,R_3\), from \(K,K_3\) respectively. We use cyclic base
change and induction of Arthur--Clozel \cite[Ch.~III]{AC} in the
form of Henniart \cite[Theorems~1--5]{Hen}. In both cases the full
orbit of distinct characters gives a cusp. Indeed a proper cuspidal
summand would have to contribute a proper nonempty invariant sublist
after base change. The finite local parameters agree by Theorem~5
there. At infinity base change splits completely and the characters
are trivial at every real place, so Theorem~4 gives spherical
parameter zero. The determinant computation gives trivial central
character by uniqueness for Hecke characters.

\subsection{Getting a linear cusp to compare}\label{lift}

There are three applications of the following argument. In each
one start with a cusp contributing to the spherical and \(q\) tests,
before any extraction at \(37,s\). The group \(P=\PGL_9\) uses the
images of the \(H\) types at \(q\) and the spherical tests along
\(\wh P\to\wh H\to\wh G\).

\begin{itemize}
\item For \(P\) simply inflate to \(\GL_9\).
\item For \(H\) introduce the group
\[
       D_9=\{(g,t)\in\GL_9\times\Gm:\det g=t^3\}.
\]
The map \((g,t)\mapsto c^{-1}g\bmod\mu_3\), \(c^3=t\), is
independent of the root chosen. Its kernel consists of
\((cI_9,c^3)\). It is surjective on rational and local points
by Hilbert 90, with integral lifts almost everywhere. Pullback
is cuspidal modulo center because the unipotent radicals agree.
Apply Labesse--Schwermer \cite[Theorem~5.2.2]{LS} to the
\emph{inclusion} \(D_9\hookrightarrow\GL_9\times\Gm\).
This gives a unitary cuspidal lift \(\Pi'\boxtimes\eta\).
Using the inclusion avoids a descent condition on functions
in that theorem.
\item For \(J\) take a cuspidal constituent on
\(\scsix\times\SL_3\) by restriction
\cite[Theorem~5.2.1]{LS}. We will specify a nonzero restriction
preserving levels in \sect{level}. Apply the same injective case
of Theorem~5.2.2 to \(\SL_3\hookrightarrow\GL_3\) on the second
factor.
\end{itemize}

Denote the linear cusp in each case by \(\Pi'\) and its degree by
\(n\). At almost every prime its projective Satake class is the
projection to \(\PGL_n(\C)\) from the given dual group. Indeed the
flag varieties for these maps agree, the larger group is the product
of its Borel with the image, and the modulus characters pull back.
Restriction of a full normalized induction gives the corresponding
induction. The same comparison applies to the spherical line and
the unramified subquotient. When only projective data are used,
determinant twists have no effect.

\subsection{Keeping the orientation at \texorpdfstring{\(q\)}{q}}\label{qlift}

\begin{lemma}\label{type}
The projective inertial multiset of \(\Pi'_q\) is that of
\(R_n\), with the marking selected by the Fourier test.
\end{lemma}
\begin{proof}
The relevant central coverings of semisimple groups have
\(3\)-power kernel. On connected hyperspecial points at \(q\)
they induce isomorphisms. Indeed raising units to a power of three
is bijective since \(q\equiv2\bmod3\), and the root groups are
identified. The same applies to adjoint translates. On passing to
a local constituent one may have to conjugate the type. After
including scalars in the linear case the image is normal of finite
index, so the local constituents are conjugate. Conjugation on
the \(A_{n-1}\) factor is by a projective matrix lifting locally
to \(\GL_n\). In particular it cannot introduce a diagram
involution. One can transport the vertex to the standard one.

Here is the compatibility of the finite characters used in this
argument. Under the central isogeny the finite tori and groups
are identified on rational points, since \(z\mapsto z^{-1}F_q(z)\)
is bijective on the geometric kernel, with \(F_q\) finite-field
Frobenius. In the Deligne--Lusztig model with condition
\(g^{-1}F_q(g)\in U F_q(U)\) modulo \(U\), lifting a point gives
this condition up to a unique central element. Indeed
\(U F_q(U)\) meets the central torus only in the identity by
root decomposition. Correcting the lift by the preceding bijection
identifies the varieties equivariantly, as the isogeny is \'etale
and the unipotents identify. This works also for
\(\Gm\times\SL_n\to\GL_n\). For a product the corresponding
cohomology gives the external tensor product. Thus the linear
factor retains the marked torus character.

Now \(\GL_n(\Z_q)=\Z_q^\times\SL_n(\Z_q)\). By a local determinant
twist we may kill the central character on scalar units, since
raising to the \(n\)-th power is bijective there. The extension
of the special linear type with this scalar action is the finite
cuspidal type for the prescribed determinant-one list. The
eigencharacters are distinct, even projectively in the sense that
no nontrivial common scalar preserves the list. Such a scalar would
have order dividing both \(n\) and \(m=19\ell\).

For clarity, the finite character gives the same Frobenius orbit
as the Green label in the level-zero correspondence. On regular
elliptic elements the Deligne--Lusztig character formula
\cite[Theorem~4.2]{DL} gives the orbit sum with positive sign in
these odd ranks. Two distinct regular orbits could not give the
same sum there. On \(\F_{q^n}^{\times}\) their difference has
squared norm \(2n(q^n-1)\) for counting measure. The complement
of the regular locus lies in \(\F_{q^{n/3}}^\times\), where its
contribution is at most \(4n^2(q^{n/3}-1)\).
Compact induction modulo the center and the level-zero formula
attributed to Bushnell--Henniart \cite[Theorem~2]{BH} in
\cite[Proposition~4.3]{Yang}, also given in \cite[Lemma~20]{Ron},
now give the claimed inertia. The rectifier is unramified.
Removing the local scalar twist preserves all ratios.
\end{proof}

\subsection{A cyclic rigidity argument}

\begin{proposition}\label{rigid}
In all three cases \(\Pi'\simeq\Pi_n\otimes(\nu\circ\det)\)
for a unitary Hecke character \(\nu\) of \(\Q\).
\end{proposition}
\begin{proof}
Base change through the cyclic tower \(\Q\subset K\subset M\).
At an ordinary prime take the power of the prescribed \(G\)-class
given by the residue degree in \(M/\Q\). It is the identity.
The dual inclusions of \(H,J\) into \(G\) are injective, so the
projective linear class raised to the same power is trivial.
Thus over \(M\) the linear base change is scalar at every place
outside a finite set. This uses the classes at primes of every
splitting type.

By \cite[Theorems~1, 4]{Hen} the base change is a unitary
isobaric sum. For each cuspidal summand \(\tau\) of degree \(d\)
the eigenvalue ratios at all good places are one. Consequently
\[
        L^S(z,\tau\times\tau^\vee)=\zeta_M^S(z)^{d^2}
\]
for a finite set \(S\) containing the archimedean and bad places.
Apply Jacquet--Shalika \cite[Proposition~(3.6)(ii), p.~802]{JS}
to the unitary cuspidal pair \(\tau,\tau^\vee\) at \(z_0=1\).
As \(z\downarrow1\), \((z-1)L^S(z,\tau\times\tau^\vee)\)
has a finite nonzero limit. Since \(\zeta_M^S\) has a simple
pole at one, \(d^2=1\). See also \cite{JPS} and
\cite[Theorem~1.4.3]{Ram}. The resulting characters coincide
by uniqueness for characters. Already over \(K\) every
summand is a character. Otherwise cyclic base change to \(M\)
would retain a higher-degree factor or give distinct conjugates
by \cite[Theorem~1]{Hen}, both impossible.

All pairwise ratios over \(K\) now factor through the same cyclic
group \(A=\Gal(M/K)\), by class field theory. This holds also
for the predicted list from \(\Pi_n\), including the
three-character list pulled up from \(K_3\).
Since the completion of \(K\) at \(q\) is unramified over \(\Q_q\), local base change to \(K\)
does not change inertia. By \lrf{type} the two projective lists
agree on a generator of \(A\) lifted to inertia at \(q\).
One permutation therefore matches every ratio on \(A\). The two
global lists differ by multiplication by one character \(\lambda\)
of \(K\).

Both multisets are \(\sigma\)-invariant. Consequently
\(\lambda^\sigma/\lambda\) permutes the predicted list by
translation. It is one of the ratios, and multiplying the entries
shows its \(n\)-th power is one. As \((m,n)=1\), it is trivial.
Descend \(\lambda\) to \(\Q\) by \cite[Theorem~2]{Hen} in
rank one. After removing the descended twist the two cusps have
equal base change to \(K\). The fibre assertion in
\cite[Theorem~1]{Hen} gives only a further character through
\(\Gal(K/\Q)\). This applies also to an orbit of three characters
inside the cyclic extension of degree nine.
\end{proof}

This proposition determines the projective local supports even at a
place where the twisting character ramifies. Untwist the local
representation before restricting to the special linear group.
At an ordinary place the spherical constituent has the projected
class, and at \(37,s\) the geometric lemma puts the torus characters
of any constituent in the same Weyl orbit. In particular we know the
\emph{oriented} \(\PGL_3\) class on the \(J\) side.

\section{The two factors of one third}\label{count}

One factor of \(1/3\) entered through the endoscopic datum in
\eqref{iota}. The second comes from counting functions on the
automorphic quotient. We will obtain the trace on \(H\) as
one third of a trace on \(P=\PGL_9\). First we must justify
discarding the central kernel of \(H\to P\).

\subsection{Central characters and the unique linear source}

For a contributing \(H\) cusp, \prf{rigid} permits us to absorb the
determinant twist of \(\Pi_9\) into \(\eta(t)\) on \(D_9\), using
\(\det g=t^3\). The new \(\eta\) satisfies \(\eta^3=1\) because
\((cI_9,c^3)\) acts trivially. At almost every rational prime
split completely in \(M\), the \(H\) class has to be one by
injectivity in \(\wh G\). The class of \(\Pi_9\) is one there as
well. The residual twist is detected faithfully in the dual center
of \(H\). Indeed evaluate it on the cocharacter induced by
\(t\mapsto(\operatorname{diag}(t^3,1,\ldots,1),t)\) of \(D_9\).
Thus \(\eta\) is trivial at those primes. Chebotarev makes it a
character of \(\Gal(M/\Q)^{\rm ab}=C_9\). It is the cube of a
character through \(K\). Such a character is a determinant
self-twist of \(\Pi_9\), by the induction construction.
This removes \(\eta\) entirely. The \(H\) representation is
therefore trivial on the adelic kernel of \(H\to P\), since the
remaining linear action there is by scalars with trivial central
character. This argument used no translation exponent at \(37,s\).

For a contributing \(P\) cusp the twist \(\nu\) of \(\Pi_9\)
satisfies \(\nu^9=1\). It is unramified at ordinary primes by
sphericity, and at \(q,s\) since their unit groups have no
quotient of order three. At 37 it is at most tamely ramified.
It is trivial at infinity. Since \((\Z/37)^\times\) is cyclic of
order 36, all these characters factor through \(K\). Hence the
only possible cusp is \(\Pi_9\) itself, viewed on \(P\).
Conversely it meets the prescribed spherical and \(q\) conditions.
It occurs once by cuspidal multiplicity one on \(\GL_9\). At \(q\)
each individual hyperspecial finite type in the average occurs
once, by compact induction modulo center, Frobenius reciprocity
and Schur's lemma. Indeed the three choices are adjoint translates,
and \(P\) contains the conjugating elements. Their finite
Deligne--Lusztig signs are positive.

\subsection{Three determinant sectors}\label{sectors}

Write \(N=\im(H(\A)\to P(\A))\). By the description using \(D_9\),
it consists of projective matrices with determinant a cube locally
everywhere. A change of linear representative multiplies the
determinant by a ninth power. Also
\[
             P(\Q)\cap N=\im(H(\Q)\to P(\Q)),
\]
since a rational number with all valuations divisible by three is
a cube, including its sign.

Take one of the three \(q\) tests at a time. On \(P\) use the level
\(V\) consisting of the pro-unipotent kernel of its hyperspecial
at \(q\), the pro-unipotent Iwahoris at \(37,s\), the ordinary
hyperspecials and the real maximal compact. The double quotient
\(P(\Q)\backslash P(\A)/V\) maps by determinant to
\begin{equation}\label{cube}
 \A^\times/(\Q^\times\A^{\times3}\det V)
       \ \simeq\ \Z_{37}^\times/(\Z_{37}^\times)^3 .
\end{equation}
Here determinants are taken on lifts. Clear valuations with a
rational number. At ordinary primes all units occur, including
at 3. At \(q,s\) all units are cubes. At 37 the pro-unipotent
Iwahori contributes only cubes. The residual rational ambiguity
is a cube, and there are exactly three sectors.

The identity sector is the corresponding \(H\) quotient with the
adelic central kernel divided out. Indeed every point in it has a
representative in \(N\). If two such representatives agree modulo
a rational multiplier and a level multiplier, the rational
determinant has valuations divisible by three everywhere.
Thus the rational multiplier, and then the level multiplier,
already lie in \(N\). The preimage of an ordinary hyperspecial is
the hyperspecial by the integral Cartan decomposition. The
exceptional levels lift up to the kernel since the principal units
there are cubes. At infinity the central isogeny is an isomorphism
on real points.

This identification works on cuspidal functions. All relevant
unipotent radicals map isomorphically. Their orbits stay in one
determinant sector, and rational translations only permute the
rational parabolics in the constant term conditions. Thus pulling
back or extending by zero preserves cuspidality. It also preserves
the real infinitesimal character. On the \(H\) side we may restrict
the filtered trace to trivial action of the adelic central kernel
by the preceding argument.

\begin{lemma}\label{sectortrace}
For every pair of strictly dominant translations, the filtered
trace on \(H\) for one \(q\) marking is one third of the
corresponding trace on \(P\).
\end{lemma}
\begin{proof}
At \(q,37,s\) push the test measures to \(P\). Their supports
lie in \(N\) locally and they are bi-invariant by the indicated
levels, since those subgroups lift. In particular both translated
operators act on the identity sector exactly as on pullback.

At an ordinary prime take a Cartan probability double coset on
\(H\) to the corresponding probability double coset on \(P\).
To see the equality of actions, the extra compact cosets modulo
the image of the \(H\) hyperspecial have diagonal unit
representatives. They commute with the Cartan element. Thus the
right cosets of the larger double coset all have representatives
in the image. Two such representatives that agree modulo the
larger compact already agree modulo its intersection with the
image. This gives the same normalized sum. The roots and
modular factors agree, so the action on Satake polynomials is
restriction along \(\wh P\to\wh H\). These operators preserve
the sectors because ordinary unit determinants are allowed in
\eqref{cube}. The real tests agree under the real isomorphism.

Finally a diagonal unit at 37 of generating determinant class
cycles the sectors by right translation and normalizes \(V\).
It commutes with the pushed operator at 37 since its conjugation
fixes the torus, preserves the Iwahori and leaves \eqref{tube}
unchanged. It commutes with every other factor as well. The three
sector traces therefore agree, including before extraction of
the two exponents. The finite lists in \sect{filter} included
\(P\) at these levels.
\end{proof}

\goodbreak
\subsection{From the row totals to a cusp form on the other group}\label{forceproof}

\begin{proof}[Proof of \thf{forced}]
On \(P\) only \(\Pi_9\) contributes. At both split places the full
linear induction restricts to the full \(H\) induction by the
common flag variety. All uniformizer characters are trivial for
the choices in \sect{places}. Thus \lrf{jacquet} and
\eqref{chambers} give \(144\cdot3=432\) at 37 and
\(240\cdot216=51\,840\) at \(s\). We need no claim about the
Jacquet dimensions of individual \(H\) constituents.
By \lrf{sectortrace} each \(q\) marking gives \(C/3\) on \(H\),
and the average has the same value.

In particular \(T_H\ne0\), giving \(\pi_H\) by \prf{trace}.
Recall that \(C=432\cdot51\,840\) is the product of the two local
Jacquet multiplicities. Substituting \(T_H=C/3\) into
the comparison for the rows gives
\[
       \frac{C}{9}|S_a|
          =\underbrace{\frac13}_{\text{endoscopy}}\ \cdot\
           \underbrace{\frac C3}_{\text{one sector}}
          =2\,488\,320 .
\]
Hence \(|S_a|=1\). Both local factors of \(C\) are divisible by
three. We needed to cancel them in characteristic zero before
applying any congruence.

By \sect{square}, two row totals agree and the third differs by
one. The total number of occurrences is therefore prime to three.
If the required \(J\) representation were absent, \prf{trace}
would give \(T_J=0\) and thus \(S_b=0\). The three column totals
would be equal, contradicting the row count. Equivalently,
\eqref{congruence} forces \(S_b\ne0\). Applying \prf{trace}
with \((b,J)\) gives \(\pi_J\) with the same \(c_p\) at every
ordinary prime, as well as the indicated local conditions at
\(q,37,s\).
\end{proof}

\section{Recovering the exceptional conjugacy class}\label{separation}

The nonvanishing argument is complete. To prove \thf{main} we
must now recover the \(E_6\) component of \(\pi_J\).
At an ordinary prime \thf{forced} gives its class in \(\wh G\)
and \prf{rigid} gives its class in \(\PGL_3\). Even these
two pieces of information can leave an ambiguity.

For example, \(u\) in \eqref{target} and \(u^{-1}\) are conjugate
in \(\wh G\) by the Weyl element \(-1\), and both have trivial
\(\PGL_3\) projection. If their adjoint \(E_6\) projections were
conjugate, a Weyl element in \(W(E_6)\) would take one to the
other already on the simply connected factor, by uniqueness of
the order-nineteen lifts. Multiplying that element by \(-1\)
would fix \(u\) in \(\wh G\). But its stabilizer is exactly
\(W(A_2)\) by \lrf{elliptic}, and \(W(A_2)\) does not contain
minus the identity on its plane.

\subsection{The test on an ordered pair}\label{pair}

Let \(t\) be an arithmetic representative in the common dual
torus. A competing class has representative \(\gamma(t)\) for
\(\gamma\in W_G\). If the projective \(A_2\) classes agree we may
multiply \(\gamma\) on the left by an element of \(W(A_2)\) to get
\begin{equation}\label{ordered}
               (\gamma^{-1}r_i)(t)=r_i(t),\qquad i=0,1 .
\end{equation}
The two roots are a basis of the character lattice of the
projective torus. Suppose the stabilizer \(W_t\) in \(W_G\) acts
transitively on the ordered pairs of roots with these two values
and inner product \(-1\). Right multiplication by a member of
\(W_t\) then makes \(\gamma\) fix both roots. The pointwise
stabilizer of their plane is generated by perpendicular reflections,
as follows by taking a generic point of the plane. It is exactly
\(W(E_6)\). We have recovered the class in \(\wh J\), and therefore
its adjoint \(E_6\) projection. Preserving the plane only setwise
would leave a possible outer action.

\begin{lemma}\label{six}
If the \(\ell\)-primary part of \(t\) is a nonidentity element
of the auxiliary cyclic group of order \(\ell\), each of the
two equalities in \eqref{ordered} determines its root uniquely.
This holds for any prime \(\ell>7\) in place of 13 with \(h\)
of order three.
\end{lemma}
\begin{proof}
The \(\ell\)-part has diagonal exponents \(zh^j\) with
\(z\in\F_\ell^\times\). On the \(E_6\) roots the exponent is
zero. On the six \(A_2\) roots the exponents are \(\pm3zh^i\),
\(0\le i<3\). On the remaining roots they have the form
\(\pm z(1-h)h^i\). For differences this follows by subtraction.
A triple with two entries equal has sum, up to scaling,
\(2+h=1-h^2\) or \(2+h^2=1-h\).
Divide all exponents by \(z(1-h)\) and raise to the sixth power.
Since \((1-h)^2=-3h\), the three answers are \(0,-27,1\).
They are distinct for \(\ell>7\), and the six \(A_2\) exponents
are distinct from one another. For \(\ell=13,z=1\) these six
are \(\pm1,\pm3,\pm4\), each occurring just once among the
240 roots. At seven the test would fail since \(-27=1\bmod 7\).

We can put the part of order prime to \(\ell\) in this torus
without moving the \(\ell\)-part. Indeed the centralizer of the
\(\ell\)-part in \(\wh J\) is connected, by uniqueness of the
order-\(\ell\) lift to the simply connected cover and connectedness
there. A semisimple element of this centralizer can therefore be
conjugated into the torus within the centralizer. Equality of root values on \(t\)
implies equality on the \(\ell\)-part by powering.
\end{proof}

If \(p\in F\) splits in \(K_3\), its complement exponent is a
multiple of three, so Frobenius acts trivially on the
\(\ell\)-group. The residue degree over \(\Q\) in \(K\) is
one or three. Raising Frobenius to that degree multiplies the
\(\ell\)-component by one or three, both invertible. Hence
\prf{varychar} gives precisely the nonzero component required
by \lrf{six}. The same test applies to a generator of the
angular inertia image at \(s\).

\subsection{The order-nine class}\label{nine}

At primes not split in \(K_3\) the complement exponent \(i\) is
prime to nine. Then \(q^i-1\) is a unit modulo \(m\), so the
element is conjugate to \(w^i\). Its nine eigenvalues are all
ninth roots and its projective three-dimensional class is that
of a three-cycle. The same holds for an inertia generator at 37.
After diagonalization the small root plane need no longer be the
one in the original coordinates. This is why we count ordered pairs.

\begin{lemma}\label{ninelemma}
On the diagonal element with all ninth roots once, the stabilizer
in \(W_G\) acts transitively on the 216 ordered adjacent pairs of
roots having both values \(\zeta_9^3\). The stabilizer of the
element has order \(432\).
\end{lemma}
\begin{proof}
Use exponents \((-36,1,\ldots,8)\) of sum zero and call a root's
exponent modulo nine its label. The roots trivial on the cube
form the \(E_6+A_2\) of \sect{dual}. In its small component the
two roots of label three have inner product \(+1\). As the
components are perpendicular, both members of a required pair
must lie in the large component.

There are 27 roots of label three in this \(E_6\). Nine are
differences. Of the 27 triples meeting all residues modulo three,
nine have each possible sum \(0,3,6\) modulo nine, giving eighteen
signed triples of label three. The nine triples of sum zero
split under index shift by three into three partitions of the
nine indices. Indeed each orbit consists of three disjoint
triples. Two triples from different partitions meet in exactly
one index. Two shared indices would determine the last, and
disjointness would require three changes by \(\pm3\) summing to
zero modulo nine, forcing all three signs equal.

For each partition the associated three roots sum to zero and
pair to \(-1\). They and their negatives form an \(A_2\).
Roots in different partitions are orthogonal since their triples
intersect once. These eighteen roots, with the two signs of
\(r_0\), exhaust the label-zero roots. Thus the stabilizer is
the Weyl group of \(A_2^3+A_1\), of order \(6^3\cdot2=432\).

In each of the three planes the root \(e_3-e_0\) has pairings
\(1,-1,0\) in some order with the three cyclic roots. Its projection
there has squared norm \(2/3\) and three possible images under
the plane Weyl group, forming an equilateral triangle. These
three squared norms already sum to two. Acting independently in
the three planes gives \(3^3\) roots, hence every label-three root
in the large component. Two such roots have inner product equal
to the number of equal coordinates minus one, since distinct
triangle vertices pair to \(-1/3\). Adjacent pairs differ in all
three coordinates. The three symmetric groups are transitive
on the \(27\cdot 2^3=216\) ordered choices.
\end{proof}

The three-cycle has a projective representative with successive
simple root labels \(3,3\) after ordering the entries.
If \(t'=x(t)\) with \(x\in W_G\), the map
\((\alpha,\beta)\mapsto(x\alpha,x\beta)\) preserves the pair's
values and inner product and intertwines \(W_t\) with
\(W_{t'}=xW_tx^{-1}\).
Thus \lrf{ninelemma} supplies the transitivity required in
\sect{pair}. Together the two lemmas give the prescribed \(E_6\)
classes at all primes of \(F\). In particular the argument does
not discard any finite set of primes that might depend on \(F\).

\section{Removing the auxiliary prime}\label{level}

The representations of \(J\) just obtained have level depending
on \(s\). We prove that on the desired factor one fixed level
suffices. There are two issues. Restriction to a central cover
might lose the spherical vector at ordinary primes. Also \(s\)
itself is a ramified prime of the larger representation.

\begin{proposition}\label{uniform}
For every finite \(F\) outside \(q,37\) there is a cuspidal
representation on split \(\scsix\) matching \(r_6\) on \(F\),
spherical at infinity with parameter zero and spherical outside
\(q,37\). At \(q,37\) it admits fixed vectors under compact open
subgroups independent of \(F\).
\end{proposition}
\begin{proof}
Take \(\pi_J\) with the local conditions obtained in the
proof of \thf{forced} (\sect{forceproof}). Write
\(\pi_0:\widetilde J=\scsix\times\SL_3\to J\) for the covering
map. We carry out the restriction of \sect{lift} on an actual
function. Choose a cusp form \(f\) in this representation,
spherical at the ordinary places and at infinity, in the chosen
type at \(q\), and fixed by the pro-unipotent Iwahori at 37.
These choices are possible by the tests and are drawn from
fixed finite lists. Take a nonzero value \(f(j)\).

The connecting map for \(\pi_0\) assigns to \(j\) an obstruction in \(\A^\times/\A^{\times3}\). On a split torus the
elementary divisors of the covering are all one except for a
single three. Thus a rational torus point acting on the left
removes all valuations of the obstruction modulo three at once,
using the product of the corresponding rational prime powers.
At the ordinary primes, integral torus points on the right remove
the unit classes without changing the value of \(f\).
This also works at 3, by the cube quotient on units in the flat
Kummer sequence. Integral classes inject into local cube classes,
so corrected integral points lift integrally almost everywhere.

At \(37,q,s\) make the remaining unit corrections by translating
the vector and compensating on the evaluation point. At the two
fixed primes we need only a finite list of representatives, and
at \(q,s\) the unit classes are already trivial. The real cube
map is bijective. With \(a'\) the correcting translation, the
pullback \(x\mapsto f(\pi_0(x)a')\) is now nonzero. It is cuspidal
because the unipotent radicals identify, and square integrable by
cuspidal rapid decrease under the finite central map. Select a
cuspidal constituent with nonzero projection on the product.
The spherical vector conditions and the projected Hecke data
are retained by the common flag varieties and normalized Satake.
At \(q,37\) take product compact opens inside the preimages and
intersect over the finitely many possible translations and types.

Use the \(\SL_3\) factor of this constituent in \prf{rigid}.
The proof of that proposition needs only the ordinary images
and the type at \(q\), so is independent of the following
recovery. Section~\ref{separation} now identifies the desired
adjoint \(E_6\) classes on \(F\). At \(s\), \lrf{six} identifies
the angular character with the one from our arithmetic parameter,
up to the target Weyl group. It is trivial on the \(E_6\) factor.
The uniformizer part is also trivial, by the simultaneous extraction
in \sect{extract}. Restricting a full Borel induction along the
cover gives the product induction. On the \(E_6\) factor this
is the normalized induction of the trivial character, irreducible
by \cite[Ch.~I, \S3]{Keys} since every reflection belongs to the
trivial-coroot reflection group. Consequently every constituent
on that factor allows a hyperspecial fixed vector at \(s\).
Here the identity in the dual torus specifies the normalized
principal series. The trivial representation would have a modulus
shift. Changing to the spherical vector removes the varying prime
from the level on \(\scsix\).
\end{proof}

\begin{proof}[Proof of \thf{main} under \eqref{hyp}]
At this fixed level and real spherical parameter there are
only finitely many cuspidal representations on \(\scsix\).
If each failed to match at some prime outside \(q,37\), choose
one such prime for each. Apply \prf{uniform} to the resulting
finite set \(F\), taking \(s\) outside it. This gives a contradiction.
The assertion about the image was proved in \lrf{elliptic}.
\end{proof}

This last use of finiteness differs from the interpolation in
\sect{filter}. There \(s\) had already been chosen and the lists
could grow with \(s\). Here one list has to work before we even
choose the primes to check.

\subsection{Scope of the congruence}\label{scope}

The elementary implication in \sect{square} extends beyond the
three-by-three square. Let \(D'\) be a finite abelian group and
\(m':D'\to\Z\). If two characters have quotient of prime-power
order \(p^r\), their unnormalized sums against \(m'\) agree modulo
every prime above \(p\) in the cyclotomic integer ring containing
their values. Indeed every \(p^r\)-th root of unity reduces to one.
If the first sum is a unit at such a prime, the second cannot vanish.

To use this argument elsewhere one would need two sums over
the same integral counts at fixed Hecke eigenvalues. Each sum
must isolate the desired endoscopic contribution, and one of
them must be shown to be a unit at the chosen prime. In our example these are the roles of the common
spherical tests, the two projections at \(q\) and the count of the
three determinant sectors. Passing from nonvanishing to
reciprocity for \(E_6\) required the separate recovery and fixed
level arguments of \sect{separation} and \sect{level}.

\appendix
\section{Arithmetic certificates and a smaller example}\label{certs}

We give the finite tests in detail so the two examples can be checked
without computing any automorphic forms. The companion program
\texttt{checks/verify.py} in the verification archive uses integer
arithmetic for all of them.

\subsection{The class number}

The field \(K\) is totally real and its eight nontrivial characters
have conductor 37. The conductor--discriminant formula gives
discriminant \(37^8\), so the Minkowski bound is
\[
              \frac{9!\,37^4}{9^9}
                 =\frac{8\,396\,241\,280}{4\,782\,969}<1756 .
\]
For \(0\le i<9\) let \(B_i=2^i\langle 2^9\rangle\) in
\(\F_{37}^\times\), and put
\(x_i=\sum_{a\in B_i}\zeta_{37}^a\).
These periods form a rational basis of \(K\), since the 36
nonconstant powers of \(\zeta_{37}\) are independent.
For \(p\ne37\), \(p\bmod37\in B_i\), the residue degree is
\(f=9/\gcd(9,i)\). At 37 take \(f=1\).
There are 31 primes with \(p^f\le1755\).

For each of the 31 it suffices to find an integer of \(K\) of
absolute norm \(p^f\). Its ideal is necessarily prime and the
Galois conjugates cover all primes over \(p\). Use 2 itself
for norm 512. For every other prime a vector
\(\sum_i c_i x_i\) with \(c_i\in\{-1,0,1\}\) suffices.
The transcript gives all the vectors. For reproducing the search,
let \(N_{ij}(a)\) count pairs in \(B_i\times B_j\) summing to
\(a\bmod37\). The coefficient of \(x_k\) in \(x_ix_j\) is
\(N_{ij}(2^k)-N_{ij}(0)\), since \(1=-\sum x_i\).
Take the determinant of multiplication in this basis. This verifies
principality throughout the bound, hence class number one.

\subsection{The units and the first prime}

Put \(b_i=\prod_{a\in B_i}(1-\zeta_{37}^a)\). They generate the
same prime ideal over 37. The eight units \(b_i/b_0\), \(1\le i<9\),
span the units modulo \(d\)-th powers for \(d=13,19\).
Indeed the dimension is eight by the unit theorem. Reduce the
eight units at the eight embeddings \(\zeta_{37}\mapsto z^{2^j}\),
\(0\le j<8\), modulo \(p\) in the following table.
Raise the results to \((p-1)/d\) and express them as powers of
the given root \(\omega\) of order \(d\).
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(d\)&\(p\)&\(z\) of order 37&\(\omega\)&Rank over \(\F_d\)\\
\midrule
13&13469&2637&8131&8\\
19&15467&13419&1217&8\\
\bottomrule
\end{tabular}
\end{center}
The table gives independent linear tests. For \(q=647429\)
one has \(q\bmod37=3\in B_8\), \(q\bmod247=42\) and
\(q\bmod3=2\). Replacing \(\zeta_{37}\) by \(X\), direct powering
in \(\F_q[X]/(\Phi_{37})\) gives \(b_i^{(q^9-1)/247}=1\) for
each \(i\). The images of the \(b_i\) belong to the degree-nine
residue field. This proves \eqref{hyp}.

\subsection{Cancelling the unit obstruction}\label{small}

We now treat \(q=4583\) separately. This time \(q\bmod37\in B_5\),
\(q\equiv2\bmod3\), \(q\equiv4\bmod19\).
The same powering test gives \(b_i^{(q^9-1)/19}=1\), which is
all we need to construct the fixed field \(M_{19}\).
Take \(\ell=691\). Then \(h=q\bmod\ell=437\) has order three.

The unit condition in \eqref{hyp} fails for this choice of \(\ell\).
To see why, take the global unit
\(e=b_1/b_0=\prod_{a\in B_0}(1+\zeta_{37}^a)\), using \(B_1=2B_0\).
If its reduction \(\bar e\) were a \(691\)st power, then
\(y=\bar e^{(q^9-1)/691}\) would equal 1.
Since \(y^{691}=1\) and \(q\) has order three modulo 691,
\(y\in\F_{q^3}\). Powering in the same cyclotomic quotient gives
\[
             y+y^q+y^{q^2}=2141\quad\text{in }\F_{4583}.
\]
The trace of 1 would be 3. The function \texttt{residue()} in the
archive's \texttt{checks/verify.py} verifies this calculation.

For every surjective homomorphism \(L_q:\F_{q^9}^{\times}\to(\F_\ell,+)\)
we therefore have \(L_q(\bar e)\ne0\), since its kernel in the cyclic
residue group consists of the \(\ell\)-th powers. Thus \(L_q\) gives
different values on \(1\) and \(e\), two generators of the unit ideal.
To cancel this dependence, prescribe the symbol at \(s\) on all units by
\[
                     L_s(\varepsilon)=-9^{-1}L_q(\varepsilon)
                       \qquad(\varepsilon\in\oc_K^\times).
\]
This is possible in the Kummer argument of \prf{varychar}.
The units modulo \(\ell\)-th powers inject into
\(K(\mu_\ell)^\times/K(\mu_\ell)^{\times\ell}\), by taking norms
and using that the extension degree divides \(\ell-1\). The
ideal generators remain independent modulo this space by
valuations. The other splitting prescriptions have relative
degree dividing 38, prime to 691.

Form just one character on ideals prime to \(qs\), by the rule
\[
 \chi'_\ell((x))=L_q(x)+\sum_{j=0}^8 h^{-j} L_s(\sigma^j x).
\]
For a global unit \(\varepsilon\), each of the nine summands equals
\(-L_q(\varepsilon)/9\), since \(L_q(\sigma\varepsilon)=hL_q(\varepsilon)\).
Thus the obstruction cancels exactly and \(\chi'_\ell\) is an
\(h\)-eigencharacter.

To identify its inertia at \(q\), choose \(x\) by the Chinese
remainder theorem with residue \(a\ne0\) at \(q\) and residue 1
at every prime above \(s\). Then \(\chi'_\ell((x))=L_q(a)\).
Evaluating on the principal id\`ele gives
\(0=\chi'_{\ell,q}(x)+L_q(a)\). Thus the local character on units
at \(q\) is \(-L_q\), as in \sect{field}.

For each orbit of ideal generators in \prf{varychar}, changing a conjugate generator
by a unit now adds a known constant. The coefficient of the free
symbol is still one or three. Thus the same simultaneous avoidance
argument works. Each prime of \(K\) above \(s\) is totally
ramified in the degree-\(\ell\) extension.

The actions still have orders nine and three, \(19\ell\) is
coprime to nine and \lrf{six} applies since \(691>7\). The inertia order at \(q\) is now \(19\cdot691\).
The three blocks of size three at \(s\) and the determinant
sectors are unchanged. This proves the remaining assertion of
\thf{main}.

\section*{Verification}

From the paper directory or the extracted archive run
\texttt{python3 -IB checks/verify.py}. The program verifies the
norm certificates and residue calculations above, the two root
systems, the translation lengths in \eqref{badlength}, the local
stabilizers, the ordered-pair orbit in \lrf{ninelemma} and the
finite arithmetic in the proof of \thf{forced}. The two numerical choices of
\(q\) use the arithmetic certificates. The trace formula and
existence of cusp forms are mathematical arguments.

An independent AI reviewer checked the research proofs and then
the mathematics and exposition of the 24-page draft of 30 December
2026. The reviewer supplied the length counterexample, the direct
operator argument and the smaller example, including the unit
obstruction added after review. There has been no formal verification.

\end{document}